\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}

\usepackage{lmodern}

\usepackage{amsmath,amssymb,amsthm}

\usepackage[margin=1in]{geometry}

\usepackage{xurl}

\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}

\hypersetup{pdftitle={Analytic bounds and convergence for the real van der Waerden radius},pdfauthor={Yair Lavi}}

\title{Analytic bounds and convergence for\\the real van der Waerden radius}

\author{Yair Lavi}

\date{6 December 2026}

\begin{document}

\maketitle

\begin{abstract}
We study the permanent of real matrices whose row and column
sums equal one. For each positive integer $n$, let $J_n$ be the matrix
with every entry $1/n$. Let $b(n)$ be the largest radius in the
Frobenius norm around $J_n$ within which every such matrix has permanent
at least $n!/n^n$.

We prove that $b(n)>3/8$ for every positive integer $n$. We also prove
that $b(n)$ converges as $n\to\infty$, with limit $L\in[51/100,1]$.

We characterize $L$ by an inequality for sums of submatrix permanents
of finite real matrices with zero row and column sums. We conjecture
that $L=1$.

\end{abstract}



\section{Introduction and main results}
\label{sec:introduction}

For a positive integer $n$, write $[n]=\{1,\ldots,n\}$ and let $S_n$
be its permutation group. The permanent of a matrix $A=(a_{ij})$ is
\[
\operatorname{per}A=\sum_{\pi\in S_n}\prod_{i=1}^n a_{i,\pi(i)}.
\]
Let $\mathbf1$ be the vector of ones, and put
\[
J_n=\frac1n\mathbf1\mathbf1^{\mathsf T},\qquad
\gamma_n=\frac{n!}{n^n},\qquad
\mathcal L_n=\{A\in\mathbb R^{n\times n}:
A\mathbf1=A^{\mathsf T}\mathbf1=\mathbf1\}.
\]
We use the Frobenius norm
$\|X\|_F=(\sum_{i,j}|x_{ij}|^2)^{1/2}$. Define
\begin{equation}\label{eq:radius}
b(n)=\sup\{r\ge0:\operatorname{per}A\ge\gamma_n
\text{ for every }A\in\mathcal L_n\text{ with }\|A-J_n\|_F\le r\}.
\end{equation}
No nonnegativity condition is imposed in \eqref{eq:radius}.
We call $b(n)$ the \emph{real van der Waerden radius}. The value $+\infty$
is allowed. For $n=1$, the only matrix with row and column sums one
is $[1]$, so $b(1)=+\infty$.
We call $A\in\mathcal L_n$ a strict violation if
$\operatorname{per}A<\gamma_n$.
Equivalently, $b(n)$ is the infimum of
the distances of strict violations, with the infimum of the empty set
equal to $+\infty$. Continuity makes the defining inequality valid on
the closed ball of radius $b(n)$ whenever this radius is finite.
A matrix is \textbf{centered} if all its row and column sums are zero.
Thus $A\in\mathcal L_n$ exactly when $A=J_n+X$ for a real centered $X$.

Minc recorded the problem of determining this radius as Problem 13 in
his 1983 survey \cite{minc1983}, attributing it to Sinkhorn's 1981 paper \cite{sinkhorn1981}.
Cheon and Wanless retained the problem in their 2005 survey and reported
no progress on it \cite[p. 337]{cheon-wanless2005}.

For comparison, the van der Waerden theorem of Egorychev and Falikman
\cite{egorychev1981,falikman1981} states that $\operatorname{per}A\ge\gamma_n$ for nonnegative
$A\in\mathcal L_n$. For $n\ge2$, it implies $b(n)\ge1/(n-1)$:
if $Q=I-J_n$ and
$X$ is centered, then $X=QXQ$ and
\[
|x_{ij}|=|\langle X,(Qe_i)(Qe_j)^{\mathsf T}\rangle_F|
\le\frac{n-1}{n}\|X\|_F,
\]
where $e_i$ is a coordinate vector and
$\langle U,V\rangle_F=\sum_{i,j}u_{ij}v_{ij}$.
Hence the radius-$1/(n-1)$ ball is entrywise nonnegative.
This lower bound tends to zero as $n\to\infty$.
Davis and GPT-6.2 Astra established a uniform lower bound
$b(n)\ge1/1000$ in every order \cite{davis-astra-uniform}, and the upper bound in
Proposition~\ref{prop:hall} for $n\ge3$ \cite{davis-astra-hall}.
We strengthen the uniform lower bound to $b(n)>3/8$ and prove
convergence to a limit $L\in[51/100,1]$. We also characterize $L$
by an inequality for sums of submatrix permanents of finite real
centered matrices. We conjecture that $L=1$.
We do not determine the exact radii $b(n)$ for $n\ge3$ in this paper.

\begin{theorem}\label{thm:uniform-radius}
For every positive integer $n$ and every real centered
$n\times n$ matrix $X$,
\begin{equation}\label{eq:uniform-gap}
0<r=\|X\|_F\le\frac38
\quad\Longrightarrow\quad
\frac{\operatorname{per}(J_n+X)}{\gamma_n}>1+\frac{r^2}{1000}.
\end{equation}
Consequently $b(n)>3/8$. Moreover, $b(1)=b(2)=+\infty$.
\end{theorem}

The coefficient $1/1000$ in \eqref{eq:uniform-gap} is chosen for a convenient uniform
statement; no optimality is claimed.

\begin{theorem}\label{thm:limit}
There is a real number $L\in[51/100,1]$ such that
$\lim_{n\to\infty}b(n)=L$.
\end{theorem}

\begin{conjecture}\label{conj:limit-one}
The limit in Theorem~\ref{thm:limit} equals one.
\end{conjecture}

Section~\ref{sec:upper-bound} recalls the block construction for the upper bound. For the lower bound, we expand $\operatorname{per}(J_n+X)$ in sums of submatrix permanents of $X$. The linear term vanishes and the quadratic term is positive for $X\ne0$. Section~\ref{sec:coefficients} controls the higher-degree terms, using Banach's theorem \cite{banach1938} and the permanent Hadamard inequality of Carlen, Lieb, and Loss \cite{carlen-lieb-loss2006}. Section~\ref{sec:lower-bounds} combines bounds for degrees five through sixteen (Table~\ref{tab:coefficients}), a geometric tail estimate, and checks for orders four through nineteen (Table~\ref{tab:small-orders}) to prove Theorem~\ref{thm:uniform-radius}.

For the limit, we compare this expansion with the corresponding unweighted subpermanent sum. Section~\ref{sec:concavity} proves concavity of both sphere minima as functions of the squared radius. Section~\ref{sec:convergence} uses a coefficient bound of Davis and GPT-6.2 Astra \cite{davis-astra-diffuse} and the gamma representation of Divoux and Wang \cite{divoux-wang2026} to prove convergence and give a finite-matrix characterization of $L$. The lower bound $L\ge51/100$ comes from the unweighted estimates; the uniform finite-order bound $3/8$ requires additional control of the order-dependent weights.

\section{A block construction for the upper bound}
\label{sec:upper-bound}

\begin{proposition}[{Davis and GPT-6.2 Astra \cite{davis-astra-hall}}]\label{prop:hall}
For $n\ge3$,
\begin{equation}\label{eq:hall-bound}
b(n)<H_n:=\sqrt{1+\frac{n}{\lfloor(n-1)^2/4\rfloor}}
=1+\frac2n+O(n^{-2}).
\end{equation}
\end{proposition}

\begin{proof}
Choose positive integers $b,d$ with $b+d=n-1$, and put $a=d+1$ and
$c=b+1$. Partition the rows into sets of sizes $a,b$ and the columns
into sets of sizes $c,d$. Let
\begin{equation}\label{eq:hall-matrix}
A=\begin{pmatrix}0&1/d\\1/b&-1/(bd)\end{pmatrix}_{(a,b)\times(c,d)},
\end{equation}
where the subscript means that each displayed entry fills its entire
block. The two types of row sums are $1$ and $(c-1)/b=1$; the two
types of column sums are $1$ and $(a-1)/d=1$. Thus $A\in\mathcal L_n$.
Its first $a=d+1$ rows have nonzero entries only in the last $d$
columns. Every permutation selects a zero entry, so
$\operatorname{per}A=0$.

Let $u$ take the values $b,-a$ on the two row sets and let $v$ take
the values $d,-c$ on the two column sets. Then
\begin{equation}\label{eq:hall-norm}
A-J_n=-\frac{uv^{\mathsf T}}{nbd},\qquad
\|A-J_n\|_F^2=\frac{ac}{bd}=1+\frac{n}{bd}.
\end{equation}
Indeed, $\|u\|_2^2=abn$ and $\|v\|_2^2=cdn$, which verify the
norm identity. Taking $b=\lfloor(n-1)/2\rfloor$ and
$d=\lceil(n-1)/2\rceil$ gives $\|A-J_n\|_F=H_n$.
Since $\operatorname{per}A=0<\gamma_n$, continuity gives strict
violations on the segment from $J_n$ to $A$, arbitrarily close to $A$
and at distance less than $H_n$ from $J_n$.
This proves \eqref{eq:hall-bound}; its expansion follows from
$bd=n^2/4-n/2+O(1)$. \end{proof}

\section{Centered coefficients and their bounds}
\label{sec:coefficients}

For an $n\times n$ matrix $X$, define its subpermanent sums and their
generating polynomial by
\begin{equation}\label{eq:subpermanent-sums}
\sigma_k(X)=\sum_{\substack{S,T\subseteq[n]\\|S|=|T|=k}}
\operatorname{per}X[S,T],\qquad
R_X(z)=\sum_{k=0}^n\sigma_k(X)z^k,
\end{equation}
where $X[S,T]$ is the indicated submatrix and $\sigma_0(X)=1$.
We also set $\sigma_k(X)=0$ for $k>n$. The terminology
\textbf{rook polynomial} for $R_X$ refers to choosing entries in distinct
rows and columns; all weights here may have either sign.
Put
\[
P_n(X)=\frac{\operatorname{per}(J_n+X)}{\gamma_n},\qquad
w_{n,k}=\frac{n^k}{(n)_k},\qquad (n)_k=\frac{n!}{(n-k)!}.
\]
Choosing which $k$ entries in a permanent monomial come from $X$ gives
the standard expansion (see also McCullagh \cite[Section 4.1]{mccullagh2014})
\begin{equation}\label{eq:permanent-expansion}
P_n(rU)=\sum_{k=0}^n w_{n,k}\sigma_k(U)r^k.
\end{equation}
The remaining $n-k$ entries contribute $(n-k)!n^{-(n-k)}$ before
normalization. If $X$ is centered, then $\sigma_1(X)=0$.
We shall prove bounds for centered $U$ with $\|U\|_F=1$.

\subsection{A signed multilinear contraction}

For a vector $y$, let $e_k(y)$ be the sum of all products of $k$
distinct coordinates, with $e_0=1$ and $e_k=0$ beyond its dimension.
For example, if $X=xy^{\mathsf T}$ with $x,y\in\mathbb R^n$ whose
coordinates each sum to zero, then
\[
\sigma_k(X)=k!e_k(x)e_k(y).
\]
Each selected submatrix has $k!$ identical permutation products, and
the sums over its row and column sets factorize.

For $n\ge2$, on $V_n=\{y\in\mathbb R^n:\sum_i y_i=0\}$ define
\begin{equation}\label{eq:scalar-norms}
s_{n,k}=\max_{\substack{y\in V_n\\\|y\|_2=1}}|k!e_k(y)|,
\qquad S_k=\sup_{n\ge2}s_{n,k},\qquad
H(z)=2+(z-1)e^z=1+\sum_{d\ge2}\frac{d-1}{d!}z^d.
\end{equation}
The coefficients of $H(z)$ are the absolute values of those of
$(1+z)e^{-z}$, whose linear term vanishes. This choice will control
the row factors in Lemma~\ref{lem:contraction}.
The symbol $[z^k]f$ denotes the coefficient of $z^k$ in a power
series $f$.

Write $U_{i:}$ and $U_{:j}$ for the $i$th row and $j$th column
of $U$, respectively.

\begin{lemma}\label{lem:contraction}
If $U$ is real and centered, $\|U\|_F=1$, and
$u_i=\|U_{i:}\|_2$, then
\begin{equation}\label{eq:contraction}
|\sigma_k(U)|\le s_{n,k}[z^k]\prod_iH(u_i z)
\le S_k[z^k]\prod_iH(u_i z).
\end{equation}
\end{lemma}

\begin{proof}
Banach's diagonal norm theorem \cite{banach1938} states that every real
symmetric $k$-linear form $B$ on a finite-dimensional Euclidean space
satisfies
\[
\max_{\|v_1\|_2=\cdots=\|v_k\|_2=1}|B(v_1,\ldots,v_k)|
=\max_{\|v\|_2=1}|B(v,\ldots,v)|.
\]

Apply this fact on $V_n$ to the column-injection form
\[
B_k(v_1,\ldots,v_k)=
\sum_{\substack{(j_1,\ldots,j_k)\in[n]^k\\j_a\ne j_b\ (a<b)}}
\prod_{\ell=1}^k(v_\ell)_{j_\ell}.
\]
Its diagonal value is $k!e_k(v)$, so its norm is $s_{n,k}$.
Let the rows of $U$ be $r_i\in V_n$. We use formal commutative
products of vectors: a degree-$k$ product $v_1\cdots v_k$ is
evaluated as $B_k(v_1,\ldots,v_k)$ and this rule extends linearly.
Formal products respect the linear relations among vectors; for
example, $(v+w)u=vu+wu$. Symmetry and multilinearity of $B_k$
make the evaluation well-defined. Exponentials in these
formal products mean their power-series expansions.
The degree-$k$ part of $\prod_i(1+zr_i)$ evaluates to $\sigma_k(U)$.
For example, its degree-two coefficient is $\sum_{i<j}r_i r_j$,
whose evaluation is
\[
\sum_{i<j}B_2(r_i,r_j)
=\sum_{i<j}\sum_{a<b}(u_{ia}u_{jb}+u_{ib}u_{ja})
=\sigma_2(U).
\]
Since $\sum_i r_i=0$, the formal identity
\begin{equation}\label{eq:compensated-product}
\prod_i(1+zr_i)=\prod_i\bigl[(1+zr_i)e^{-zr_i}\bigr]
\end{equation}
holds. For $d\ge2$ the degree-$d$ coefficient of a single compensated
factor is $(-1)^{d-1}(d-1)r_i^d/d!$, while the linear coefficient
is zero. Bound each evaluated product by
$s_{n,k}\prod_i\|r_i\|_2^{d_i}$ and take absolute values only after
the column-injection contraction. The resulting scalar coefficients
are those of $\prod_i H(u_i z)$, proving \eqref{eq:contraction}. \end{proof}

Roos recalls the diagonal norm principle in \cite[Lemma 2.1]{roos2015} and
applies it to permanents of rectangular matrices with zero column
sums in \cite[Lemma 2.2]{roos2015}.

\subsection{Bounds in every degree}

\begin{lemma}\label{lem:all-degrees}
For every real centered unit $U$ and $2\le k\le n$,
\begin{equation}\label{eq:all-degree-bounds}
|\sigma_k(U)|<3\sqrt{k}(3/2)^{k/2},\qquad
w_{n,k}|\sigma_k(U)|<\frac{11}{4}\sqrt{k}(63/40)^k.
\end{equation}
In addition, with $0^0=1$,
\begin{equation}\label{eq:hadamard-coefficients}
w_{n,k}|\sigma_k(U)|\le\sqrt{V(n,k)},\qquad
V(n,k)=\frac{n^n}{k^k(n-k)^{n-k}}.
\end{equation}
\end{lemma}

\begin{proof}
We first derive scalar and product estimates, then a
Hadamard bound for the weighted coefficients. The two bounds control
complementary ranges of $k/n$; combining them gives \eqref{eq:all-degree-bounds}.

\emph{Scalar and product bounds.} We first bound the elementary symmetric
coefficients, following Roos \cite[Lemma 2.2]{roos2015}.
For a real centered unit vector $y$ and complex $z$,
the arithmetic--geometric mean inequality gives
\[
\left|\prod_i(1+zy_i)\right|^2
\le\left(1+\frac{|z|^2}{n}\right)^n.
\]
Here the linear terms cancel on summing $|1+zy_i|^2$.
Cauchy's coefficient estimate, optimized at
$|z|^2=nk/(n-k)$, yields
\begin{equation}\label{eq:scalar-cauchy}
s_{n,k}\le k!(e/k)^{k/2}e^{-kf(\alpha)/2},\qquad
\alpha=k/n,\qquad
f(\alpha)=1+\frac{1-\alpha}{\alpha}\log(1-\alpha).
\end{equation}
The endpoint $k=n$ is the limit as $|z|\to\infty$, with $f(1)=1$.
Integration of the increasing function $-\log(1-t)$ over the grid
cells of width $1/n$ gives
\begin{equation}\label{eq:weight-bound}
\log w_{n,k}=\sum_{j=0}^{k-1}-\log(1-j/n)\le kf(\alpha).
\end{equation}
For $x\ge0$, $H(x)\le e^{3x^2/4}$: its derivative is $xe^x$,
and $e^{x-3x^2/4}\le e^{1/3}<3/2$. Therefore
\begin{equation}\label{eq:row-product-bound}
[z^k]\prod_iH(u_i z)
\le\inf_{t>0}t^{-k}e^{3t^2/4}
=(3e/(2k))^{k/2}.
\end{equation}
Concavity of $\log x$ bounds its trapezoidal sum by its integral,
and hence
\begin{equation}\label{eq:factorial-bound}
\log k!\le\int_1^k\log x\,dx+\tfrac12\log k,
\qquad k!\le e\sqrt{k}(k/e)^k.
\end{equation}
Equations \eqref{eq:contraction}, \eqref{eq:scalar-cauchy}--\eqref{eq:factorial-bound} imply both
$|\sigma_k(U)|\le e\sqrt{k}(3/2)^{k/2}$ and
\begin{equation}\label{eq:weighted-scalar-bound}
w_{n,k}|\sigma_k(U)|
\le e\sqrt{k}\bigl((3/2)e^{f(\alpha)}\bigr)^{k/2}.
\end{equation}

\emph{Hadamard bound.} The complex Hadamard inequality for permanents
\cite[Theorem 1.1]{carlen-lieb-loss2006}, written in row form by transposition, gives the
following bound for every complex $n\times n$ matrix $A$;
see also Cobos, Kühn, and Peetre \cite[Theorem 5.1]{cobos-kuhn-peetre2006}:
\begin{equation}\label{eq:permanent-hadamard}
|\operatorname{per}A|\le\frac{n!}{n^{n/2}}\prod_i\|A_{i:}\|_2.
\end{equation}
For a short derivation, view the real permanent as a symmetric $n$-linear form in
its rows. Banach's identity recalled above and arithmetic--geometric
means give its norm as
\[
\max_{\|v\|_2=1}n!\left|\prod_jv_j\right|=n!n^{-n/2}.
\]
Homogeneity proves the real case. For complex $A$, use
$|\operatorname{per}A|\le\operatorname{per}(|A|)$, where entrywise
modulus preserves row norms. Roos \cite[Remark 2.3]{roos2015} also records this
diagonal-norm derivation. Apply \eqref{eq:permanent-hadamard} to $J_n+zU$.
Row centering gives row norms squared $1/n+|z|^2u_i^2$.
Since $\sum_i u_i^2=1$, arithmetic--geometric means give
\[
|P_n(zU)|\le\prod_i(1+n|z|^2u_i^2)^{1/2}
\le(1+|z|^2)^{n/2}.
\]
Cauchy's estimate at $|z|^2=k/(n-k)$ proves \eqref{eq:hadamard-coefficients}, or equivalently
\begin{equation}\label{eq:entropy-bound}
w_{n,k}|\sigma_k(U)|\le e^{kh(\alpha)/2},\qquad
h(\alpha)=-\log\alpha-\frac{1-\alpha}{\alpha}\log(1-\alpha).
\end{equation}
The endpoint gives the bound one.

\emph{Combination of the estimates.} Differentiation shows that $f$
increases and $h$ decreases on $(0,1)$. Use \eqref{eq:weighted-scalar-bound} for
$\alpha\le7/10$ and \eqref{eq:entropy-bound} for $\alpha\ge7/10$.
Summing the series for $e$ through degree two and bounding the
remaining terms by $(1/6)\sum_{j\ge0}4^{-j}$ gives $e<11/4$.
Together with this estimate, the rational comparisons
\begin{equation}\label{eq:base-comparisons}
\begin{aligned}
(33/8)^7(3/10)^3&<(63/40)^{14},\\
(10/7)^7(10/3)^3&<(63/40)^{14}
\end{aligned}
\end{equation}
bound both exponential bases by $63/40$.
This proves \eqref{eq:all-degree-bounds}. \end{proof}

\subsection{Coefficients of degrees two to five}

\begin{lemma}\label{lem:low-degrees}
Let $U=(u_{ij})$ be real, centered, and of Frobenius
norm one, and put $T=\sum_{i,j}u_{ij}^3$. Then
\begin{equation}\label{eq:low-degree-identities}
\sigma_2(U)=\tfrac12,\qquad
\sigma_3(U)=\tfrac23T,\qquad
\sigma_4(U)\ge-\tfrac38+\tfrac34T^2,
\end{equation}
and
\begin{equation}\label{eq:degree-five}
|\sigma_5(U)|\le\frac{50\sqrt6}{243}<\frac{51}{100}.
\end{equation}
The identities use the convention $\sigma_k=0$ above the order.
\end{lemma}

\begin{proof}
On the centered subspace, Newton's identities give
$B_2(v,v)=-\|v\|_2^2$ and $B_3(v,v,v)=2\sum_jv_j^3$.
Contracting the degree-two and degree-three terms of \eqref{eq:compensated-product} proves
the first two formulas in \eqref{eq:low-degree-identities}; see also McCullagh \cite[Section 4.2]{mccullagh2014}.
For the quartic, put
\[
A_4=\sum_i\|U_{i:}\|_2^4,\quad B_4^*=\sum_j\|U_{:j}\|_2^4,\quad
E_4=\sum_{i,j}u_{ij}^4,\quad G_4=\operatorname{tr}((UU^{\mathsf T})^2).
\]
McCullagh's centered quartic expansion \cite[Section 4.2]{mccullagh2014}, in our
normalization, gives
\[
\sigma_4(U)=\frac18+\frac{G_4}4
-\frac34(A_4+B_4^*)+\frac32E_4.
\]
For each $2\times2$ submatrix with rows $i<j$ and columns $k<\ell$, set
$a=u_{ik}u_{j\ell}$ and $b=u_{i\ell}u_{jk}$. Directly summing gives
\[
\sum(a^2+b^2)=\tfrac12(1-A_4-B_4^*+E_4),\qquad
\sum ab=\tfrac14(G_4-A_4-B_4^*+E_4).
\]
Consequently
\begin{equation}\label{eq:quartic-squares}
\sigma_4(U)+\tfrac38=\tfrac34E_4+
\sum_{i<j,\ k<\ell}(a^2+ab+b^2).
\end{equation}
Each summand is nonnegative, and Cauchy--Schwarz gives
$T^2\le E_4\sum_{i,j}u_{ij}^2=E_4$. This proves \eqref{eq:low-degree-identities}.

For a centered real unit vector $y$, Newton's identities also give
\[
5!e_5(y)=24\sum_i y_i^5-20\sum_i y_i^3
=\sum_i y_i^2(24y_i^3-20y_i).
\]
Maximizing the absolute cubic on $[-1,1]$ gives
$s_{n,5}\le20\sqrt{10}/9$.
For the nonnegative unit vector $u$ of row norms, expansion gives
\[
5![z^5]\prod_iH(u_i z)=20\sum_i u_i^3-16\sum_i u_i^5
\le20\sqrt{15}/9,
\]
by maximizing $20x-16x^3$ on $[0,1]$. Their product divided by
$5!$ in \eqref{eq:contraction} proves \eqref{eq:degree-five}. \end{proof}

\section{Two scalar tables and the lower bounds}
\label{sec:lower-bounds}

For $r>0$ and real centered $U$ with $\|U\|_F=1$, the cubic and
quartic bounds in \eqref{eq:low-degree-identities} give
\begin{equation}\label{eq:rook-lower-expression}
\frac{R_{rU}(1)-1}{r^2}
\ge\frac12-\frac38r^2-\frac4{27}
-\sum_{k\ge5}|\sigma_k(U)|r^{k-2}.
\end{equation}
Indeed, the minimum over real $T$ of
$(2/3)rT+(3/4)r^2T^2$ is $-4/27$.
The following scalar table gives sharper bounds on $|\sigma_k(U)|$
for $5\le k\le16$; Lemma~\ref{lem:all-degrees} controls the remaining tail. For the finite
permanent expansion \eqref{eq:permanent-expansion}, the same method includes the weights
$w_{n,k}$, so the table supplies both unweighted and weighted bounds.
A second table covers sixteen small matrix orders.

\subsection{Extremal vectors with two coordinate values}

A symmetric multiaffine polynomial, meaning a polynomial of degree at
most one in each coordinate and invariant under coordinate
permutations, attains its maximum on
$\sum_i y_i=0$, $\sum_i y_i^2=1$ at a vector with at most two
coordinate values. This follows from Kova\v{c}ec, Kuhlmann, and Riener
\cite[Theorem 2]{kovacec-kuhlmann-riener2012}: such a polynomial is a linear combination of the
elementary symmetric polynomials, and the constraints fix
$e_1=0$ and $e_2=-1/2$.
The authors indicate that this result follows by adapting the proof
of \cite[Theorem 1]{kovacec-kuhlmann-riener2012}. Their theorem applies when the degree is at
least three; objectives of degree at most two are constant on the
constraint set. Apply the same result to the negative polynomial
to treat the absolute maximum.

For the objective $|e_k(y)|$, replacing $y$ by $-y$ leaves the value
unchanged, so we may assume that its positive and negative
multiplicities satisfy $p\le q$. The two values of a centered unit
vector must then be
\begin{equation}\label{eq:two-values}
\sqrt{\frac{q}{p(p+q)}},\qquad
-\sqrt{\frac{p}{q(p+q)}},
\end{equation}
up to an overall sign. Adding zero coordinates shows that $s_{n,k}$
is nondecreasing in $n$, and \eqref{eq:scalar-cauchy} bounds it uniformly for fixed $k$.
Consequently, $S_k=\lim_{n\to\infty}s_{n,k}$.
Take maximizing two-value vectors along dimensions tending to infinity.
Along a subsequence either $p$ is fixed or $p\to\infty$.
The products $\prod_i(1+y_i z)$ for these vectors $y$ converge
locally uniformly, respectively, to
\begin{equation}\label{eq:limiting-products}
G_p(z)=(1+z/\sqrt p)^p e^{-\sqrt p z},\qquad
G_\infty(z)=e^{-z^2/2}.
\end{equation}
In the second case the largest coordinate tends to zero, and the
logarithm of the product is $-z^2/2+o(1)$ because its linear term
vanishes and its squared coordinates sum to one. Each limit in
\eqref{eq:limiting-products} is also realized by the corresponding sequence \eqref{eq:two-values}.
Coefficient convergence thus proves
\begin{equation}\label{eq:scalar-supremum}
S_k=\sup_{p\in\mathbb N\cup\{\infty\}}|k![z^k]G_p(z)|.
\end{equation}

\subsection{A rational bound for the row-norm product}

Write $f\preceq g$ when every coefficient of $g-f$ is nonnegative.
The function in \eqref{eq:scalar-norms} satisfies
\begin{equation}\label{eq:gaussian-cubic-majorant}
H(z)\preceq e^{z^2/2}+(z^3/3)e^{z^2/10}.
\end{equation}
For $d\ge1$, the comparison in degree $2d$ is
\[
\frac{2d-1}{(2d)!}\le\frac1{2^d d!},
\]
equivalently $(2d-1)!!\ge2d-1$, where the double factorial is
$1\cdot3\cdots(2d-1)$.
The odd coefficients agree in degrees three and five. Starting from
degree $2d+3$, the ratio of consecutive odd coefficients on the left
is $1/[(2d+2)(2d+5)]$, at most the right-side ratio $1/[10(d+1)]$.
This proves \eqref{eq:gaussian-cubic-majorant}.

Since $u_i=\|U_{i:}\|_2\ge0$ and the series in \eqref{eq:gaussian-cubic-majorant} have
nonnegative coefficients, we may substitute $u_i z$ for $z$ and
multiply the resulting coefficientwise inequalities over $i$.
For $A\subseteq[n]$, set $v_A=\sum_{i\in A}u_i^2$.
Since $\sum_i u_i^2=1$, expansion gives
\[
\begin{aligned}
&\prod_{i=1}^n\left[e^{u_i^2z^2/2}
+\frac{u_i^3z^3}{3}e^{u_i^2z^2/10}\right]\\
&\quad=\sum_{A\subseteq[n]}\frac{z^{3|A|}}{3^{|A|}}
\left(\prod_{i\in A}u_i^3\right)
\exp\!\left(\frac{z^2}{2}\left(1-\frac45v_A\right)\right).
\end{aligned}
\]
For $|A|=j$, the cubic factors contribute degree $3j$ and the
exponential contributes an even degree $2m$, so $k=3j+2m$.
For $j>0$, the cubic factors obey
\[
\prod_{i\in A}u_i^3
\le(v_A/j)^{j/2}\prod_{i\in A}u_i^2,
\qquad \sum_{|A|=j}\prod_{i\in A}u_i^2\le1/j!.
\]
For $j>0$, the maximum of $v^{j/2}(1-4v/5)^m$ on $[0,1]$ occurs at
$v=\min\{1,5j/[4(j+2m)]\}$. To give a rational upper bound after
taking that maximum, define
\[
\theta_j(x)=
\begin{cases}
x^{j/2},&j\text{ even},\\
x^{(j-1)/2}\min\{1,x+1/4\},&j\text{ odd}.
\end{cases}
\]
For $0\le x\le1$ it satisfies $\theta_j(x)\ge x^{j/2}$, since
$\sqrt{x}\le\min\{1,x+1/4\}$. It follows that
\begin{equation}\label{eq:occupancy-cap}
k![z^k]\prod_iH(u_i z)\le \beta_k:=
k!\sum_{3j+2m=k}
\frac{\theta_j(v/j)(1-4v/5)^m}{3^j j!2^m m!},
\end{equation}
where for $j>0$ the value of $v$ is the maximizing one just given;
for $j=0$ the numerator means one.
For $k=6$ replace this $\beta_k$ by its minimum with $23$.
Indeed, if $p_d=\sum_i u_i^d$, direct expansion gives
\[
6![z^6]\prod_iH(u_i z)=15+40p_3^2-50p_6\le23.
\]
Jensen's inequality with weights $u_i^2$ gives $p_6\ge p_3^4$,
and $15+40t-50t^2\le23$ for every real $t$.

\subsection{The coefficient table}

The following table supplies bounds $|\sigma_k(U)|\le c_k$ for
$5\le k\le16$. For $13\le k\le16$, it also gives
$w_{n,k}|\sigma_k(U)|\le d_k$ for every $n\ge k$.
For $13\le k\le16$, $N_k$ is the chosen cutoff order: we bound
$w_{n,k}|\sigma_k(U)|$ by $\sqrt{V(n,k)}$ from \eqref{eq:hadamard-coefficients} for
$k\le n\le N_k$, and by $w_{n,k}c_k$ for $n>N_k$.
The entries $N_k,d_k$ are omitted where they are not used.
\begin{table}[htbp]
\centering
\caption{Coefficient bounds $c_k$, crossover orders $N_k$, and weighted bounds $d_k$.}
\label{tab:coefficients}
\[
\begin{array}{c|r|r|r}
k&c_k&N_k&d_k\\\hline
5&51/100&-&-\\
6&23/36&-&-\\
7&3/4&-&-\\
8&3/2&-&-\\
9&7/4&-&-\\
10&3/2&-&-\\
11&9/4&-&-\\
12&7/2&-&-\\
13&4&20&1297/2\\
14&5&21&1116\\
15&6&23&1772\\
16&6&24&6537/2
\end{array}
\]
\end{table}
To verify the table, first bound \eqref{eq:scalar-supremum} by rational arithmetic. Put
$\epsilon_k=k\bmod2$, and define integer polynomials
\begin{equation}\label{eq:polynomial-recurrence}
\mathcal P_0(v)=1,\quad\mathcal P_1(v)=0,\quad
\mathcal P_k(v)=-(k-1)
\bigl(v^{1-\epsilon_k}\mathcal P_{k-1}(v)+\mathcal P_{k-2}(v)\bigr).
\end{equation}
Logarithmic differentiation of $G_p$ gives
$k![z^k]G_p=p^{-\epsilon_k/2}\mathcal P_k(1/p)$.
For $p\ge4$ set $x=2/\sqrt p\in[0,1]$ and expand
\[
x^{\epsilon_k}\mathcal P_k(x^2/4)
=\sum_j a_{k,j}\mathsf T_j(x),\qquad A_k=\sum_j|a_{k,j}|,
\]
where $\mathsf T_j(\cos\theta)=\cos(j\theta)$ defines the Chebyshev
polynomial $\mathsf T_j$. Since $|\mathsf T_j(x)|\le1$ on $[-1,1]$,
\begin{equation}\label{eq:signed-cap}
S_k^2\le M_k:=\max\left\{
\mathcal P_k(1)^2,
\frac{\mathcal P_k(1/2)^2}{2^{\epsilon_k}},
\frac{\mathcal P_k(1/3)^2}{3^{\epsilon_k}},
\frac{A_k^2}{4^{\epsilon_k}}\right\}.
\end{equation}
The last term includes $p=\infty$. All quantities are rational:
the change of basis is given explicitly by
\begin{equation}\label{eq:chebyshev-conversion}
x^m=2^{1-m}\sum_{j=0}^{\lfloor m/2\rfloor}
\binom mj2^{-\mathbf1_{\{2j=m\}}}\mathsf T_{m-2j}(x)
\quad(m>0),\qquad x^0=\mathsf T_0(x).
\end{equation}
Here and below $\mathbf1_E$ is one when the condition $E$ holds and
zero otherwise. Formula \eqref{eq:chebyshev-conversion} follows by expanding
$((e^{i\theta}+e^{-i\theta})/2)^m$ and grouping conjugate terms.

We now verify the table, including its uniformity in $n$.
The bound $c_5=51/100$ follows from \eqref{eq:degree-five}.
For $6\le k\le16$, generate $\mathcal P_k$ by \eqref{eq:polynomial-recurrence}, convert by
\eqref{eq:chebyshev-conversion}, and compute $M_k$ and $\beta_k$ by \eqref{eq:signed-cap} and \eqref{eq:occupancy-cap}.
The first comparison below holds for $6\le k\le16$; the other two
hold for the retained entries $13\le k\le16$:
\begin{equation}\label{eq:table-comparisons}
M_k\beta_k^2\le(k!c_k)^2,\qquad
V(N_k,k)\le d_k^2,\qquad w_{N_k+1,k}c_k\le d_k.
\end{equation}
These are finite rational comparisons using the displayed formulas.
In degree six, $M_6=400$ and $\beta_6=23$ give explicitly
\[
|\sigma_6(U)|\le\frac{\sqrt{M_6}\,\beta_6}{6!}
=\frac{20\cdot23}{720}=\frac{23}{36}.
\]
For illustration, $M_7=793881/256$ and $\beta_7=336/5$ give the
sharper coefficient cap $297/400<3/4$.
The first comparison in \eqref{eq:table-comparisons} proves the remaining $c_k$ bounds
by \eqref{eq:contraction}.
For fixed $k$, $V(n,k)$ increases with $n$ whereas $w_{n,k}$
decreases: differentiating its logarithm gives
$\partial_n\log V=\log(n/(n-k))>0$, and each factor
$(1-j/n)^{-1}$ of $w_{n,k}$ decreases. Thus the other two
comparisons cover $n\le N_k$ and $n\ge N_k+1$, respectively,
by \eqref{eq:hadamard-coefficients} and the $c_k$ bound. No enumeration of matrix orders
is hidden in Table~\ref{tab:coefficients}.

\subsection{A uniform rook bound}

\begin{proposition}\label{prop:rook-bound}
Every finite real centered square or rectangular
matrix $X$ satisfies
\begin{equation}\label{eq:rook-bound}
0<r=\|X\|_F\le\frac{51}{100}
\quad\Longrightarrow\quad R_X(1)>1+r^2/500.
\end{equation}
\end{proposition}

For a rectangular matrix the definition \eqref{eq:subpermanent-sums} uses row and column subsets of
equal size. Adding zero rows or columns makes it square and changes
neither its norm nor its subpermanent sums.

\begin{proof}
Write $X=rU$ and use \eqref{eq:rook-lower-expression}, with the coefficients $c_k$
from Table~\ref{tab:coefficients}.
For $k\ge17$, use $\sqrt{k}\le k/4$ and
$3/2<(49/40)^2$ in \eqref{eq:all-degree-bounds}, obtaining
$|\sigma_k(U)|<(3/4)k(49/40)^k$.
At $r_0=51/100$, put $q_0=49r_0/40=2499/4000$.
Since $\sum_{k\ge17}kq^k=q^{17}(17-16q)/(1-q)^2$ for $0<q<1$,
the required rational comparisons are
\begin{equation}\label{eq:rook-rational-checks}
\begin{aligned}
\frac12-\frac38r_0^2-\frac4{27}&>\frac{254}{1000},\\
\sum_{k=5}^{16}c_k r_0^{k-2}&<\frac{203}{1000},\\
\frac{3}{4r_0^2}\frac{q_0^{17}(17-16q_0)}{(1-q_0)^2}
&<\frac{49}{1000}.
\end{aligned}
\end{equation}
Their difference exceeds $(254-203-49)/1000=1/500$.
Every subtracted term in the bounding series increases with $r$,
so the same lower bound holds throughout $0<r\le r_0$.
This proves \eqref{eq:rook-bound}. \end{proof}

\subsection{Proof of Theorem~\ref{thm:uniform-radius}}

\begin{proof}
We treat $n\ge20$ and $4\le n\le19$ separately at radius $3/8$,
then extend the bounds to smaller radii. The orders $n=1,2,3$ are
handled directly, and compactness gives the strict inequality
$b(n)>3/8$.

For $n\ge4$, completing the same square with the finite weights gives
the following lower bound for the normalized terms through degree four:
\begin{equation}\label{eq:weighted-low-degrees}
Q_n(r)=\frac{w_{n,2}}2-\frac38w_{n,4}r^2
-\frac4{27}\frac{w_{n,3}^2}{w_{n,4}}.
\end{equation}
By \eqref{eq:all-degree-bounds}, the normalized tail starting at degree seventeen is at most
\begin{equation}\label{eq:finite-tail}
\mathcal T(r)=\frac{11}{16r^2}
\frac{q^{17}(17-16q)}{(1-q)^2},\qquad q=63r/40<1.
\end{equation}
We first treat all $n\ge20$ at $r=3/8$. Put
$Q_\infty(r)=1/2-3r^2/8-4/27$. The difference
$Q_n(r)-Q_\infty(r)$ multiplied by $(n-1)(n-2)(n-3)$ is
\[
\frac{(n-2)(n-3)}2+\frac{8(n-3)}{27}
-\frac{3r^2}{8}(6n^2-11n+6).
\]
At $n=20+z$ and $r=3/8$ this becomes
$47z^2/256+79075z/13824+295555/6912$, positive for $z\ge0$.
Monotonicity of the weights and Table~\ref{tab:coefficients} therefore give, at $r=3/8$,
\begin{equation}\label{eq:large-order-margin}
\frac{P_n(rU)-1}{r^2}
\ge Q_\infty(r)
-\sum_{k=5}^{12}w_{20,k}c_k r^{k-2}
-\sum_{k=13}^{16}d_k r^{k-2}
-\mathcal T(r)>\frac3{50}.
\end{equation}
The last inequality is a single rational comparison of the twelve
rows in Table~\ref{tab:coefficients} and the expression \eqref{eq:finite-tail}.

For $4\le n\le19$, use
\begin{equation}\label{eq:small-order-caps}
E_{n,k}=\min\{w_{n,k}c_k,\lceil\sqrt{V(n,k)}\rceil\}
\qquad(5\le k\le\min(n,16)).
\end{equation}
Three improved degree-five caps will also be used:
\begin{equation}\label{eq:special-degree-five}
w_{8,5}|\sigma_5(U)|\le\tfrac32,\qquad
w_{9,5}|\sigma_5(U)|\le\tfrac{13}{10},\qquad
w_{10,5}|\sigma_5(U)|\le\tfrac65.
\end{equation}
To verify them, the two-value reduction \eqref{eq:two-values} gives
\begin{equation}\label{eq:finite-fifth-norm}
s_{n,5}^2=\max_{1\le p\le\lfloor n/2\rfloor}
\frac{\left(120\sum_{j=0}^5
\binom pj\binom{n-p}{5-j}(n-p)^j(-p)^{5-j}\right)^2}
{(np(n-p))^5},
\end{equation}
where a binomial coefficient is zero outside its usual range.
For $n=8,9,10$ this is, respectively,
$50/3$, $540800/27783$, and $21609/1000$.
These are four or five rational evaluations each. Formula \eqref{eq:occupancy-cap}
gives $\beta_5=80/9$, so \eqref{eq:contraction} and squaring
$w_{n,5}s_{n,5}\beta_5/120$ prove \eqref{eq:special-degree-five}.
Replace $E_{8,5},E_{9,5},E_{10,5}$ in \eqref{eq:small-order-caps} by their minima
with these caps.

The next table gives strict lower bounds, in units of $1/1000$, for
\begin{equation}\label{eq:small-order-margin}
Q_n(3/8)-\sum_{k=5}^{\min(n,16)}E_{n,k}(3/8)^{k-2}
-\mathbf1_{\{n>16\}}\mathcal T(3/8).
\end{equation}
An empty sum is zero. Each entry follows by substitution in
\eqref{eq:weighted-low-degrees}--\eqref{eq:small-order-margin}; the integer ceiling in \eqref{eq:small-order-caps} is checked by squaring
consecutive integers.
\begin{table}[htbp]
\centering
\caption{Strict lower bounds for the expression in \eqref{eq:small-order-margin}, in units of $1/1000$.}
\label{tab:small-orders}
\[
\begin{array}{c|r@{\qquad}c|r}
n&\text{lower bound}\times1000&n&\text{lower bound}\times1000\\\hline
4&5&12&2\\
5&174&13&13\\
6&46&14&34\\
7&8&15&56\\
8&18&16&76\\
9&29&17&63\\
10&25&18&76\\
11&7&19&88
\end{array}
\]
\end{table}
For example, the entry for $n=12$ follows from
\[
\begin{aligned}
Q_{12}(3/8)&=\frac{271}{880},\\
Q_{12}(3/8)-\sum_{k=5}^{12}E_{12,k}(3/8)^{k-2}
&=\frac{30518505007}{10334765056000}>\frac{2}{1000}.
\end{aligned}
\]
Every tabulated integer is at least $2$; hence \eqref{eq:small-order-margin} exceeds
$1/1000$ in each of these orders.
In all these estimates the bounding
expression is a constant minus positive multiples of powers of $r$.
For $n\ge20$, retain $Q_n(r)\ge Q_\infty(r)$ for $r\le3/8$,
which also follows from its displayed difference.
Consequently the checks at $3/8$ prove \eqref{eq:uniform-gap} on the entire smaller
ball for $n\ge4$.

For $n=1$, the only centered matrix is zero, so \eqref{eq:uniform-gap} is vacuous
and $b(1)=+\infty$, as noted after \eqref{eq:radius}.
For $n=2$, direct expansion gives $P_2(X)=1+\|X\|_F^2$ at every
norm, and hence $b(2)=+\infty$.
For $n=3$, a centered three-vector satisfies
$|\sum_j y_j^3|\le\|y\|_2^3/\sqrt6$, as follows by substituting
the two-value possibilities \eqref{eq:two-values}. Column centering gives
$\|U_{i:}\|_2^2\le2/3$: the other two rows sum to $-U_{i:}$
and their squared norms total at least $\|U_{i:}\|_2^2/2$.
Thus
\[
|T|\le\frac1{\sqrt6}\sum_i\|U_{i:}\|_2^3
\le\frac1{\sqrt6}\sqrt{\frac23}=\frac13,
\]
and $(P_3(rU)-1)/r^2\ge3/4-r\ge3/8$ through $r=3/8$.
This proves \eqref{eq:uniform-gap} in every order. For each fixed $n\ge2$, its strictly
positive margin on the radius-$3/8$ sphere extends slightly by
compactness and continuity. Combined with the already proved inner
ball, this yields $b(n)>3/8$ and completes Theorem~\ref{thm:uniform-radius}.
\end{proof}

\section{Concavity of the sphere minima}
\label{sec:concavity}

The next observation turns a lower bound on one sphere into a bound
on its ball. It will also give a positive margin on an annulus, uniform
over the matrix order. No assertion about monotonicity along individual
rays is needed.

\begin{lemma}\label{lem:concavity}
For each $n\ge2$, both functions
\begin{equation}\label{eq:sphere-minima}
s\longmapsto\min_{\substack{X\in\mathbb R^{n\times n}\text{ centered}\\
\|X\|_F^2=s}}P_n(X),\qquad
s\longmapsto\min_{\substack{X\in\mathbb R^{n\times n}\text{ centered}\\
\|X\|_F^2=s}}R_X(1)
\end{equation}
are continuous and concave on $[0,\infty)$.
\end{lemma}

\begin{proof}
Continuity follows by scaling the fixed compact unit sphere;
continuity at zero follows directly from the polynomials. Fix $s>0$
and a minimizing matrix for either function. It has two distinct rows
$a,b$, since equal rows and zero column sums would make it zero.
Hold all other rows fixed and replace these two by
\begin{equation}\label{eq:row-variation}
\frac{a+b}{2}+u\frac{a-b}{2},\qquad
\frac{a+b}{2}-u\frac{a-b}{2}.
\end{equation}
Row and column sums remain zero. Each function being minimized is affine in each row separately, so
its value under \eqref{eq:row-variation} is a polynomial in $u$ of degree at most two.
Replacing $u$ by $-u$ interchanges the two rows and leaves the value
unchanged. The polynomial is therefore even, hence affine in $u^2$.
The squared norm changes from $s$ to
$s+(u^2-1)\|a-b\|_2^2/2$. Thus a small interval around $u=1$
supplies an affine upper bound for the sphere minimum on a neighborhood
of $s$, with equality at $s$.

For completeness, a continuous function with such a local affine
upper support at every interior point is concave. Otherwise subtract
a chord on an interval where the function dips below the chord.
The difference has a negative global minimum attained in the interior.
At any point attaining that minimum, a local affine upper support
must have slope zero: either nonzero slope would put the support
below the minimum on one side. It then forces the difference to be
constant nearby. The set of global minimum points is therefore both
open and closed in the open chord interval. Since it is nonempty,
it is the whole interval, contradicting the zero endpoint values by
continuity. This proves concavity in \eqref{eq:sphere-minima}. \end{proof}

Both functions equal one at $s=0$. In particular, if either is at
least one on a sphere, it is at least one throughout the ball.

\section{Convergence and a criterion for the limit}
\label{sec:convergence}

A finite real centered matrix $Y$ is a rook violation if $R_Y(1)<1$.
We compare the weighted expansion \eqref{eq:permanent-expansion} with the rook polynomial
\eqref{eq:subpermanent-sums}. For each fixed $k$, $w_{n,k}\to1$, so zero padding transfers
a fixed finite rook violation to permanent violations in large
orders. However, $w_{n,n}=n^n/n!$ grows exponentially, and
coefficientwise convergence alone does not control matrices that vary
with the order. The uniform annular margin obtained from
Proposition~\ref{prop:rook-bound} and Lemma~\ref{lem:concavity}, a coefficient estimate, and a
gamma-integral tail bound provide the
uniform comparison needed for the reverse direction.

Define the threshold over all finite orders by
\begin{equation}\label{eq:rook-threshold}
c_*:=\inf\{\|Y\|_F:Y\text{ is a finite real centered square matrix},
\ R_Y(1)<1\},\qquad \inf\varnothing=+\infty.
\end{equation}
Rectangular matrices give the same threshold by zero padding.
Proposition~\ref{prop:rook-bound} gives $c_*\ge51/100$.

\begin{theorem}\label{thm:criterion}
With $c_*$ as in \eqref{eq:rook-threshold},
\begin{equation}\label{eq:limit-criterion}
\lim_{n\to\infty}b(n)=\min\{c_*,1\}.
\end{equation}
In particular, Theorem~\ref{thm:limit} holds. For every $0<\rho\le1$,
\begin{equation}\label{eq:finite-matrix-criterion}
L\ge \rho\quad\Longleftrightarrow\quad
R_Y(1)\ge1\text{ for every finite real centered }Y
\text{ with }\|Y\|_F<\rho.
\end{equation}
\end{theorem}

\subsection{A positive margin for the subpermanent sum}

Let $a=1/2$ and, for $n\ge2$, define
\[
\mu_n(s)=\min_{\substack{Y\in\mathbb R^{n\times n}\text{ centered}\\
\|Y\|_F^2=s}}(R_Y(1)-1).
\]
Proposition~\ref{prop:rook-bound} gives $\mu_n(a^2)\ge a^2/500=1/2000$.
For $a<\rho<c_*$, definition \eqref{eq:rook-threshold} gives $\mu_n(\rho^2)\ge0$.
Lemma~\ref{lem:concavity} therefore yields
\begin{equation}\label{eq:annular-margin}
\mu_n(s)\ge\frac{a^2}{500}\frac{\rho^2-s}{\rho^2-a^2}
\qquad(a^2\le s\le \rho^2).
\end{equation}
The right side does not depend on $n$. This is the positive margin
we shall transfer to finite permanent spheres.

\subsection{A uniform coefficient estimate for radii below one}

\begin{lemma}\label{lem:coefficient-tail}
Fix $0<r<1$. There are $q\in(0,1)$ and positive
$A_n$ depending only on $r,n$ such that, for every real centered
$n\times n$ matrix $X$ with $\|X\|_F=r$,
\begin{equation}\label{eq:coefficient-tail}
w_{n,k}|\sigma_k(X)|\le A_nq^k\quad(2\le k\le n),
\qquad \log A_n=O_r(\sqrt n).
\end{equation}
\end{lemma}

The subscript $r$ means that the implicit constant may depend on this
fixed radius, but not on $X$ or $n$.

\begin{proof}
Let $\lambda_1,\ldots,\lambda_n$ be the singular values
of $X$, and define $h_k(\lambda)$ by
\[
\sum_{k\ge0}h_k(\lambda)z^k=\prod_{i=1}^n(1-z\lambda_i)^{-1}.
\]
Thus $h_k$ is the sum of all monomials of total degree $k$ with
weakly increasing indices. The coefficient bound of Davis and
GPT-6.2 Astra \cite[equation (2)]{davis-astra-diffuse} applies to every real centered $X$
and gives
\begin{equation}\label{eq:spectral-bound}
w_{n,k}|\sigma_k(X)|\le
\frac{n^n k!(n-k)!}{n!k^k(n-k)^{n-k}}h_k(\lambda)
\le(n+1)h_k(\lambda).
\end{equation}
We include a derivation using only the zero row and column sums,
following the Gaussian construction of Divoux and Wang
\cite[Lemma 3.3]{divoux-wang2026} and the centered product estimate in \cite[§3.3]{divoux-wang2026}.
Choose a real singular-value decomposition $X=UDV^{\mathsf T}$,
where $U,V$ are orthogonal and $D=\operatorname{diag}(\lambda_i)$.
Let $\zeta_i$ be independent complex Gaussian variables of density
$\pi^{-1}e^{-|z|^2}$ on the complex plane, so
$\mathbb E|\zeta_i|^2=1$, and set
\[
\xi=UD^{1/2}\zeta,\qquad
\eta=VD^{1/2}\overline\zeta,\qquad
W=\|\xi\|_2^2=\|\eta\|_2^2=\sum_i\lambda_i|\zeta_i|^2.
\]
Both $\xi$ and $\eta$ have coordinate sum zero: every singular
vector corresponding to a positive singular value is orthogonal
to $\mathbf1$. For $k$-element row and column sets $S,T$,
Gaussian pairing gives
\[
\mathbb E\!\left[\prod_{i\in S}\xi_i\prod_{j\in T}\eta_j\right]
=\operatorname{per}X[S,T],
\qquad
\sigma_k(X)=\mathbb E[e_k(\xi)e_k(\eta)].
\]
For any complex vector $y$ with $\sum_i y_i=0$,
arithmetic--geometric means give
\[
\left|\prod_i(1+zy_i)\right|^2
\le\left(1+\frac{|z|^2\|y\|_2^2}{n}\right)^n.
\]
Cauchy's coefficient estimate, optimized at
$|z|^2=nk/((n-k)\|y\|_2^2)$, yields
\[
|e_k(y)|^2\le
\frac{n^{n-k}}{k^k(n-k)^{n-k}}\|y\|_2^{2k}.
\]
The zero vector is immediate; for $k=n$ take the limit of radii
tending to infinity. Since $|\zeta_i|^2$ are independent
mean-one exponential variables, the multinomial formula gives
$\mathbb E W^k=k!h_k(\lambda)$. Apply the last scalar estimate to
$\xi$ and $\eta$, take expectations, and multiply by $w_{n,k}$.
This proves the first inequality in \eqref{eq:spectral-bound}.

For $k<n$, the prefactor is the reciprocal of the probability at
$k$ for a binomial random variable with parameters $n,k/n$.
This is a largest point probability, as is checked by ratios of
successive probabilities, and is at least $1/(n+1)$.
At $k=n$ the prefactor equals one.

Set $s=(1+r)/2$, $q=r/s$, and $\nu_i=\lambda_i/r$.
Then $r<s<1$, $\sum_i\nu_i^2=1$, and $\sum_i\nu_i\le\sqrt n$.
The power series for $-\log(1-x)$ gives
\[
-\log(1-x)\le x+\frac{x^2}{2(1-s)}\quad(0\le x\le s),
\]
and hence
\[
\prod_i(1-s\nu_i)^{-1}
\le\exp\left(s\sqrt n+\frac{s^2}{2(1-s)}\right).
\]
Positivity of its coefficients gives
$h_k(\lambda)=r^kh_k(\nu)\le q^k\prod_i(1-s\nu_i)^{-1}$.
Set
\begin{equation}\label{eq:coefficient-prefactor}
A_n=(n+1)\exp\left(s\sqrt n+\frac{s^2}{2(1-s)}\right).
\end{equation}
Together with \eqref{eq:spectral-bound}, this proves \eqref{eq:coefficient-tail}.
\end{proof}

\subsection{The gamma integral and its tail}

Let $G_d$ denote a positive random variable with gamma density
$e^{-v}v^{d-1}/(d-1)!$ for integer $d\ge1$. For
$T=n/G_{n+1}$, direct integration gives
$\mathbb ET^k=w_{n,k}$ for $0\le k\le n$. The gamma representation
of Divoux and Wang \cite[Lemma 3.4]{divoux-wang2026} therefore reads
\begin{equation}\label{eq:gamma-integral}
P_n(X)-1=\mathbb E(R_X(T)-1).
\end{equation}
The polynomial is a finite sum and all its required moments exist.
We use the gamma-integral comparison strategy of Divoux and Wang
\cite[Section 3]{divoux-wang2026}. The coefficient estimate from \cite{davis-astra-diffuse} controls the tail,
while the annular bound \eqref{eq:annular-margin} supplies a positive contribution near $T=1$.
Only the region where $T$ is too large can carry uncontrolled
negative values. We bound its absolute contribution next.

\begin{lemma}\label{lem:gamma-tail}
Fix $0<r<1$ and $0<h\le1$, and take $q,A_n$ from
Lemma~\ref{lem:coefficient-tail}. Uniformly over real centered $\|X\|_F=r$,
\begin{equation}\label{eq:gamma-tail}
\mathbb E\bigl[|R_X(T)-1|\mathbf1_{\{T>1+h\}}\bigr]
\le\frac{A_n}{1-q}
\left(e^{-nh^2/24}+e^{-(1-q)nh/4}\right)=o(1)
\end{equation}
as $n\to\infty$.
\end{lemma}

\begin{proof}
Put $K=\lfloor nh/[2(1+h)]\rfloor$. Multiplying the
gamma density by $T^k$ and normalizing changes its shape to
$n+1-k$, so
\begin{equation}\label{eq:tilted-gamma}
\mathbb E[T^k\mathbf1_{\{T>1+h\}}]
=w_{n,k}\Pr\{G_{n+1-k}<n/(1+h)\}.
\end{equation}
For $k\le K$, the definition of $K$ gives
\[
n+1-k\ge\frac{n(1+h/2)}{1+h}.
\]
The identity
$\mathbb E e^{-tG_d}=(1+t)^{-d}$ and exponential Markov inequality
with $t=h/2$ bound this probability by $e^{-nh^2/24}$.
Indeed, its negative logarithm divided by $n$ is at least
\begin{equation}\label{eq:gamma-exponent}
\frac{(1+h/2)\log(1+h/2)-h/2}{1+h}\ge\frac{h^2}{24}.
\end{equation}
For the last inequality put $x=h/2$ and write the numerator as
$\int_0^x\log(1+t)\,dt$. It is at least
$x^2/[2(1+x)]$, since $\log(1+t)\ge t/(1+t)\ge t/(1+x)$.
Now $(1+x)(1+h)\le3$.
For $k>K$ we use the full moment in \eqref{eq:tilted-gamma} and
\[
q^{K+1}\le e^{-(1-q)(K+1)}\le e^{-(1-q)nh/4},
\]
because $h\le1$ and $\log q\le-(1-q)$.
Since $\sigma_1(X)=0$, summing the coefficient bound \eqref{eq:coefficient-tail} over
$2\le k\le K$ and $k>K$ gives the two geometric tails in \eqref{eq:gamma-tail}.
Their exponential decay dominates $\log A_n=O_r(\sqrt n)$,
which proves the uniform $o(1)$ assertion. \end{proof}

\subsection{Proof of the convergence theorem}

\begin{proof}
Put $L_*=\min\{c_*,1\}$. Proposition~\ref{prop:hall} gives
$\limsup_n b(n)\le1$. If $c_*<1$, definition \eqref{eq:rook-threshold} supplies a
fixed centered $Y$ with $R_Y(1)<1$ and norm arbitrarily close to
$c_*$ from above. Add zero rows and columns to obtain $Y^{(n)}$
in each sufficiently large order. Its norm and nonzero coefficients
are unchanged; only finitely many such coefficients exist. Therefore
\[
P_n(Y^{(n)})=\sum_k w_{n,k}\sigma_k(Y)\longrightarrow R_Y(1)<1.
\]
These are strict violations for all large $n$, so
$\limsup_n b(n)\le\|Y\|_F$. Taking the infimum and combining
with the upper endpoint one gives
\begin{equation}\label{eq:limsup}
\limsup_{n\to\infty}b(n)\le L_*.
\end{equation}

For the reverse bound, recall $a=1/2$ and
$L_*\ge51/100>a$. Choose $a<r<\rho<L_*$ and $\delta>0$ so small that
\[
a<r(1-\delta)<r(1+\delta)<\rho,
\qquad \delta<h:=\min\{1,\rho/r-1\}.
\]
These constants are fixed independently of $n$ and $X$.
For every centered $\|X\|_F=r$, \eqref{eq:rook-threshold} gives
$R_X(T)-1=R_{TX}(1)-1\ge0$ on $0<T\le1+h$:
indeed $\|TX\|_F\le \rho<c_*$.
On $|T-1|\le\delta$, the stronger bound \eqref{eq:annular-margin} gives
\begin{equation}\label{eq:positive-margin}
R_X(T)-1\ge d:=\frac{a^2}{500}
\frac{\rho^2-r^2(1+\delta)^2}{\rho^2-a^2}>0.
\end{equation}
The variable $G_{n+1}$ has mean and variance both $n+1$, by direct
integration of its first two moments. Hence $G_{n+1}/n\to1$ in
probability, and $\Pr\{|T-1|\le\delta\}\to1$.
Equations \eqref{eq:gamma-integral}, \eqref{eq:gamma-tail}, and \eqref{eq:positive-margin} give, uniformly over the
entire radius-$r$ sphere,
\[
P_n(X)-1\ge d\Pr\{|T-1|\le\delta\}-o(1)>0
\]
for all sufficiently large $n$. Lemma~\ref{lem:concavity} extends this inequality
with weak sign to the whole radius-$r$ ball, giving $b(n)\ge r$.
Letting $r\uparrow L_*$ proves $\liminf_n b(n)\ge L_*$.
Together with \eqref{eq:limsup} this proves \eqref{eq:limit-criterion}.
Finally, for $0<\rho\le1$, $\min\{c_*,1\}\ge \rho$ is equivalent
to $c_*\ge \rho$, which by \eqref{eq:rook-threshold} is precisely the absence of a
strict rook violation of norm less than $\rho$. This proves \eqref{eq:finite-matrix-criterion}.
\end{proof}

Taking $\rho=1$ in \eqref{eq:finite-matrix-criterion} gives the finite-matrix form of Conjecture~\ref{conj:limit-one}:
\begin{equation}\label{eq:limit-one-criterion}
\sum_{k\ge0}\sigma_k(Y)\ge1
\quad\text{for every finite real centered matrix }Y
\text{ with }\|Y\|_F<1.
\end{equation}
Proposition~\ref{prop:rook-bound} proves this inequality through radius $51/100$.
The remaining interval up to one is not resolved here.

\section*{Acknowledgments}

The proofs in this paper were developed by OpenAI's GPT models (Sol and Astra) and Anthropic's Claude Fable models under the author's guidance. The author has reviewed the resulting proof arguments. The author takes full responsibility for the contents of this paper.

\end{document}